\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Implication depth and finite representability}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Implication Depth and Finite Representability of Point Predicates},
  pdfkeywords={Heyting implication, rational points, arithmetical hierarchy, finite representability}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{dashedarrowright}{21E2}
  \pdfglyphtounicode{notlessequal}{2270}
  \pdfglyphtounicode{subsetnoteql}{228A}
  \pdfglyphtounicode{tfm:txsyb/A}{1D538}
  \pdfglyphtounicode{tfm:txsyb/P}{2119}
  \pdfglyphtounicode{tfm:txsyb/Q}{211A}
  \pdfglyphtounicode{tfm:txsyb/Z}{2124}
  \pdfglyphtounicode{tfm:txsyb/N}{2115}
  \pdfglyphtounicode{tfm:txsyb/R}{211D}
  \pdfglyphtounicode{tfm:txmia/M}{1D510}
  \pdfglyphtounicode{tfm:txsy/L}{2112}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\hd}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\N}{\mathbb N}
\newcommand{\mW}{\mathcal W}
\newcommand{\mL}{\mathcal L}
\newcommand{\mC}{\mathcal C}
\newcommand{\imp}{\Rightarrow}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\SB}{\operatorname{SB}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Nrd}{\operatorname{Nrd}}
\newcommand{\rat}{\dashrightarrow}
\newcommand{\piz}[1]{\Pi^0_{#1}}
\newcommand{\sig}[1]{\Sigma^0_{#1}}
\newcommand{\qbar}{\overline{\Q}}
\newcommand{\fld}[1]{P_{\Spec #1}}
\newcommand{\bx}{\mathbf x}
\begin{document}
\title{Implication Depth and Finite Representability\\of Point Predicates}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
A finite-type scheme over \(\Q\) determines a predicate on fields by the existence of a rational point. Finite unions and intersections of these predicates again admit finite-type representatives. We classify the decision problems that arise when one also allows Heyting implication in the lattice of arbitrary unions. For proper inputs and implication depth at most \(r\ge1\), comparison and equality on all field extensions are \(\piz{r+1}\)-complete. Finite-type representability and definability by one first-order sentence are both \(\sig{r+2}\)-complete. The lower bounds hold with projective inputs of dimension at most seven. The predicates in these lower bounds agree with one fixed curve on every algebraic extension of \(\Q\) and every extension of a completion of \(\Q\). A separate construction proves the same depth-one bounds for a single implication between two point predicates, with the antecedent fixed in the representability problem and the target of dimension at most twelve. The proof combines a reduced norm equation on a curve with cyclic extensions that encode successive number quantifiers.
\end{abstract}



\section{When does one scheme suffice?}

For a finite-type \(\Q\)-scheme \(X\), put \(P_X(K)=[X(K)\ne\varnothing]\) for every extension \(K/\Q\). Write \(U\le V\) if \(U(K)\) implies \(V(K)\) for every \(K\). Products and disjoint unions realize conjunction and disjunction. A third operation asks whether obtaining a point of \(X\) will always be sufficient for obtaining a point of \(Y\). At the first level it has the concrete meaning
\begin{equation}\label{eq:all}
 (P_X\imp P_Y)(K)=1\quad\Longleftrightarrow\quad
      \text{for every } L/K,\quad X(L)\ne\varnothing\ \Longrightarrow\ Y(L)\ne\varnothing .
\end{equation}
For a smooth geometrically integral curve \(X\) and proper \(Y\), this asks for a \(K(X)\)-point of \(Y\). Can one find a single finite-type scheme whose points detect this condition as \(K\) varies?

For iteration we work in the lattice \(\mL\) of arbitrary unions of finite-type point predicates. The operation \(U\imp V\) is the largest element \(D\) of this lattice satisfying \(D\wedge U\le V\). Equivalently,
\begin{equation}\label{eq:open}
 U\imp V=\bigvee_{P_Z\wedge U\le V} P_Z ,
\end{equation}
where \(Z\) ranges over finite-type schemes. Section~\ref{sec:upper} proves \eqref{eq:all}. At higher depth the distinction between \eqref{eq:open} and unrestricted quantification over extensions matters on infinitely generated fields. Example~\ref{ex:sem} separates them already at depth two.

An expression is a finite tree whose leaves are point predicates \(P_X\) and whose operations are \(\wedge,\vee,\imp\). The empty scheme and \(\Spec\Q\) give the constants \(0\) and \(1\). Depth is the maximum number of implication nodes on any root-to-leaf path, so a finite union of implications between leaves has depth one. The infinite join in \eqref{eq:open} specifies the meaning of the operation. It is never part of the input code.

\subsection{Main results}
Write \(\N=\{0,1,\ldots\}\). We use the arithmetical hierarchy with computable many-one reductions. Thus \(\sig{1}\) consists of the computably enumerable (c.e.) sets, and \(\piz{j}\) and \(\sig{j}\) have computable matrices with \(j\) alternating blocks of number quantifiers starting with a universal and an existential block, respectively. A problem is complete if it belongs to the indicated class and every set in the class reduces to it.

\begin{theorem}[Comparison and representability]\label{th:main}
Fix \(r\ge1\). Take expressions of depth at most \(r\) with proper finite-type leaves over \(\Q\). Compare predicates on all extensions of \(\Q\). Each problem below is complete for the indicated class.
\[
\begin{array}{@{}lcc@{}}
\toprule
\text{Question about the input expressions} &r=1&r\ge2\\
\midrule
 U\le V\ \text{or, separately, } U=V&\piz{2}&\piz{r+1}\\
 U=P_X\text{ for some finite-type scheme }X&\sig{3}&\sig{r+2}\\
 U\text{ is defined by one first-order ring sentence}&\sig{3}&\sig{r+2}\\
\bottomrule
\end{array}
\]
The representability problem remains \(\sig{r+2}\)-complete if the requested model must be projective of dimension at most seven. For \(r\ge2\) this also holds with bound three. At depth one all bounds remain valid for arbitrary finite-type leaves.
\end{theorem}

\begin{theorem}[Fixed arithmetic observations]\label{th:fixed}
There is one smooth projective geometrically integral curve \(W/\Q\) for which all the lower bounds of Theorem~\ref{th:main} hold with the following restrictions.
\begin{enumerate}
\item The inputs use a fixed finite collection of projective schemes and integer fibers of two fixed projective families. Each input scheme has dimension at most seven.
\item Every output predicate in the reductions agrees with \(P_W\) on every algebraic extension of \(\Q\) and on every extension of every completion of \(\Q\). All have regular hull \(1\).
\item In the reductions for representability, positive instances have the indicated small projective models and negative instances admit no first-order definition. At depth one the entire input, even a pair of expressions for comparison, contains just one implication. Its two operands are fixed.
\end{enumerate}
\end{theorem}

Here \emph{regular hull \(1\)} means that every field \(K/\Q\) has a regular extension on which the predicate holds. The restrictions concern outputs of the reductions. They give no general bound on the dimension of representatives of arbitrary positive instances.

The \emph{trace} on a class of fields is the restriction of the predicate to that class. In trace problems we first evaluate the expression in \(\mL\) and then restrict the answers. In particular, \eqref{eq:open} continues to use all extensions.

\begin{theorem}[Traces on number fields]\label{th:trace}
There is a computable sequence of distinct cyclic cubic fields \(E_i\) such that the sets
\[
                      \{i:U(E_i)=1\}
\]
obtained from proper inputs at depth at most \(r\) are exactly the c.e.\ sets for \(r=1\) and exactly the \(\piz{r}\) sets for \(r\ge2\). One fixed family and fixed projective inputs of dimension at most seven suffice. The same conclusions hold on a computable sequence of quadratic fields with dimension bound twelve.

In either construction write \(p=2\) for cubic tests and \(p=3\) for quadratic tests. Comparison and equality on all number fields, or just those of degree prime to \(p\), are \(\piz{r+1}\)-complete. On either domain existence of a finite-type representative is \(\sig{r+2}\)-complete for \(r\ge2\). At depth one we give a \(\sig{3}\) upper bound and a \(\sig{2}\)-hardness result for this last question.
\end{theorem}

The instances of Theorem~\ref{th:fixed} all have the same representative \(W\) on number fields. Theorem~\ref{th:trace} therefore requires different instances. In Section~\ref{sec:probes} we show how much information can already be recovered from the function fields \(E_i(W)\).

\begin{theorem}[A single implication]\label{th:single}
There exist a fixed smooth projective geometrically integral curve \(C/\Q\) and a projective family \(Z\to\A^1\) with \(\dim Z_t\le12\) such that, given \(t\in\N\), finite-type representability of
\[
                         P_C\imp P_{Z_t}
\]
on all extensions is \(\sig3\)-complete. The same holds for first-order definability. Comparing this expression with \(P_{\PP^1}\imp P_{Z_t}\), by inclusion in that direction or by equality, is \(\piz2\)-complete. Both expressions satisfy the arithmetic restrictions in Theorem~\ref{th:fixed}(ii).
\end{theorem}

The two depth-one restrictions are different. Theorem~\ref{th:fixed} fixes both operands of an implication and varies one more scheme outside it. Theorem~\ref{th:single} varies the consequent and allows no connective outside the implication.

\subsection{Prior work and method}

The point predicate is the support of the detection functor of a variety \cite[\S3b]{KR}. Daans, Dittmann and Fehm \cite[Lemma~6.5]{DDF} describe the correspondence with existential formulas. In positive model theory the basic open sets of the space of types are compact, and every compact open is basic \cite[Lemma~2.4]{Hay}. In our setting one can take the space of positive types in zero variables for characteristic-zero fields. Inequations can be written positively by introducing inverses. We give the elementary compactness argument below.

For a geometrically integral variety, inclusion of existential theories passes from the constant fields to the corresponding function fields \cite[Proposition~5.1]{AF}. A separate issue is whether one sentence in the constant field detects a given point on the function field. In \cite[Theorem~1.1]{Li} the author gives a genus-one curve and a surface for which no such first-order sentence works on all fields. That paper also treats the proper-target compactness criterion and an interval of point predicates indexed by subsets of \(\N\) \cite[Proposition~2.1 and \S7]{Li}. The problem here is uniform. We construct \emph{finite expressions} for indexed lists, control their depth, and determine the complexity of deciding which expressions have a single finite-type representative.

For the geometric part we use integer Diophantine representation \cite{Jones}, the specialization of homomorphisms of abelian varieties \cite{MB}, and the cohomological Hasse principle for function fields \cite{Kato,Jan,KS}. Moret-Bailly \cite[Theorem~11.2]{MB} uses elliptic curves to interpret integers over formally real function fields. We need one family that determines which fields contain one of an enumerated list of extensions. The necessity argument must handle arbitrary constants. The local-global theorem enters only in producing positive witnesses over number fields.

\hd{Why depth one needs a separate proof}
Suppose we can realize a rule of the form \(B\vee\bigvee_{i\in S}D_i\) by a finite expression, with each \(D_i\) necessary when present. Finite representability then detects finiteness of \(S\). For c.e.\ sets this gives only \(\sig{2}\)-hardness. Instead, at depth one we keep the entire infinite list fixed and vary a single projective scheme which makes precisely the enumerated terms redundant. The question becomes cofiniteness, which is \(\sig{3}\)-complete.

\hd{Organization}
Section~\ref{sec:upper} proves the upper bounds. Sections~\ref{sec:curve} and~\ref{sec:norm} encode lists of number fields by one implication. Sections~\ref{sec:labels} and~\ref{sec:logic} use this construction to represent arbitrary levels of the hierarchy. Section~\ref{sec:reductions} proves the main lower bounds. Section~\ref{sec:single} treats a single implication. Section~\ref{sec:probes} isolates the information recorded by a fixed sequence of function fields.

\section{Finite witnesses and upper bounds}\label{sec:upper}

\subsection{The semantics at a field}

Every finite-type predicate is expressed by an existential ring sentence. A finite affine cover suffices, and rational denominators can be cleared. Conversely, splitting a quantifier-free formula into disjuncts and expressing \(a\ne0\) by \(ab=1\) with a new variable gives such a scheme for every existential sentence.

\begin{lemma}\label{l:compact}
For \(U\in\mL\), the following conditions are equivalent.
\begin{enumerate}
\item \(U\) is compact, meaning that every cover by a union of elements of \(\mL\) has a finite subcover.
\item \(U=P_Z\) for some finite-type scheme \(Z\).
\item One first-order sentence in the language of rings defines \(U\) over all characteristic-zero fields.
\end{enumerate}
Formula~\eqref{eq:all} holds for every pair of finite-type schemes.
\end{lemma}
\begin{proof}
Apply (i) to the defining union of \(U\) and take a finite disjoint union. The implication (ii) to (iii) was just explained. For (iii) to (i), refine the cover to finite-type predicates. If no finite subfamily covers \(U\), the characteristic-zero field axioms, the defining sentence and all the negations of the covering sentences are finitely satisfiable. First-order compactness gives a contradiction.

Every witness \(Z\) in \eqref{eq:open} remains positive under extension. This proves one direction of \eqref{eq:all}. Conversely suppose the right side of \eqref{eq:all} holds. The field axioms and the atomic diagram of \(K\), including inequations, imply the material implication from the sentence for \(X\) to that for \(Y\). Finitely many diagram conditions suffice. Existentially quantify the finitely many named elements in them. The result is a finite-type condition true at \(K\) whose conjunction with \(P_X\) implies \(P_Y\). This is a witness in \eqref{eq:open}.
\end{proof}

\hd{A first calculation}
Let \(D_a\) denote the predicate that \(a\) is a square in the field under consideration. Then
\[
                       D_2\imp D_3=D_3\vee D_6 .
\]
Indeed it suffices to test \(K(\sqrt2)\) in \eqref{eq:all}. When \(2\) is nonsquare in \(K\), a square root of \(3\) there must be of the form \(x+y\sqrt2\), with \(xy=0\). For \(x=0\) this gives \(6=(2y)^2\). Conversely either square root in \(K\) suffices after adjoining \(\sqrt2\). If \(2\) is already a square, the equality is immediate. In this example a disjoint union of two zero-dimensional schemes represents the implication.

\hd{Proper predicates}
We call \(U\) proper if it is a union of proper finite-type predicates. Each proper finite-type predicate is a finite union of predicates of smooth projective integral varieties of no greater dimension. Indeed, stratify into smooth integral quasi-projective pieces and take smooth projective compactifications by resolution in characteristic zero \cite{Hir}. Each compactification has a rational map to the original proper scheme. Lang--Nishimura \cite[Theorem~3.6.11]{PoonenQ} transfers points back over every extension. For a smooth scheme that becomes reducible after base change, apply the lemma to the component containing the given point. The rational map has dense domain on every such component.

\begin{lemma}[Generic points]\label{l:generic}
Let \(V\) be proper in the above sense and \(X\) smooth projective integral. Then
\[
                    P_X\le V\quad\Longleftrightarrow\quad V(\Q(X))=1 .
\]
For arbitrary \(U\in\mL\), the element \(U\imp V\) is proper. At every finitely generated \(K/\Q\),
\begin{equation}\label{eq:fg}
 (U\imp V)(K)=1\quad\Longleftrightarrow\quad
       \forall L/K\ \big(U(L)=1\ \Longrightarrow\ V(L)=1\big).
\end{equation}
\end{lemma}
\begin{proof}
A positive answer at the generic point gives a rational map to a proper summand, so Lang--Nishimura proves the first assertion. For \eqref{eq:fg} only sufficiency needs proof. Choose a smooth projective integral model \(X\) of \(K\). We claim \(P_X\wedge U\le V\). For a field \(D\) carrying an \(X\)-point and satisfying \(U\), the generic field of each component of \(X_D\) contains \(K\) and \(D\) via the projections. Hence \(V\) holds there. On the component containing a \(D\)-point, Lang--Nishimura over \(D\) gives \(V(D)=1\). This proves the claim and supplies the witness \(P_X\).

Every positive evaluation in \eqref{eq:open} descends to a finitely generated subfield by taking the coordinates of a point of one witness. The preceding argument replaces that witness there by a smooth projective one. This proves properness. In particular, for arbitrary \(K\) and proper \(V\), the exact test is
\[
 (U\imp V)(K)=1\ \Longleftrightarrow\
 \begin{gathered}
 \text{there is a finitely generated } K_0/\Q,\ K_0\subseteq K,\ \text{such that}\\
 \text{every extension of } K_0\text{ satisfying }U\text{ satisfies }V .
 \end{gathered}
\]
For the reverse direction apply \eqref{eq:fg} at \(K_0\) and extend to \(K\).
\end{proof}

For a smooth geometrically integral curve \(C\) and a proper scheme \(Y\), formula~\eqref{eq:all} now gives, at \emph{every} \(K\),
\begin{equation}\label{eq:genericC}
                (P_C\imp P_Y)(K)=1
               \quad\Longleftrightarrow\quad Y(K(C))\ne\varnothing .
\end{equation}
Necessity uses the generic point, and sufficiency uses Lang--Nishimura over each extension of \(K\).

\subsection{Effective bounds}

\hd{Coding conventions}
We use equations in projective space over \(\Q\) for proper predicates. Every proper predicate of finite type has such a presentation by the preceding compactification argument. For arbitrary finite-type inputs, a finite list of affine charts suffices. Their disjoint union has the desired predicate, independently of gluing data.

Inclusion between two finite-type predicates is uniformly c.e. by first-order completeness and proof search from the recursive axioms for fields of characteristic zero. Before applying the proper tests, replace each proper leaf by an equivalent finite union of smooth projective integral predicates. Enumerate candidates and run inclusion searches in both directions in parallel. This terminates on every projective code. It also works on chart lists under the promise that their predicate admits a proper representative. No decision procedure for this promise is needed. Standard polynomial algorithms over \(\Q\) test dimension, smoothness and integrality and compute the integral components of smooth projective products.

For an expression \(U\) let \(I_U\) consist of finite-type predicates \(c\) with \(c\le U\), coded as above. With proper inputs it suffices to use finite unions of smooth projective integral predicates instead, by Lemma~\ref{l:generic}. In each setting \(U\) is the union of the predicates in \(I_U\).

\begin{proposition}\label{p:upper}
For proper inputs the restricted membership relation \(c\in I_U\) is uniformly c.e.\ at depths zero and one and uniformly \(\piz r\) at depths at most \(r\ge2\). For arbitrary inputs the c.e.\ assertion holds through depth one with all finite-type tests.
\end{proposition}
\begin{proof}
Conjunction tests both conditions. For implication the defining adjunction gives
\begin{align}
 c\in I_{U\imp V}&\quad\Longleftrightarrow\quad
     \forall b\ (b\in I_U\ \Longrightarrow\ c\wedge b\in I_V),\label{eq:ideal}\\
 c\in I_{P_X\imp V}&\quad\Longleftrightarrow\quad c\wedge P_X\in I_V .\notag
\end{align}
The quantifier ranges over the chosen test codes. At depth one the antecedent has depth zero, so it is a finite-type predicate by products and disjoint unions. The second test then applies without a universal quantifier. In the unrestricted case compactness gives the disjunction test
\[
 c\in I_{U\vee V}\ \Longleftrightarrow\
 \exists b,d\ (b\in I_U,\ d\in I_V,\ c\le b\vee d).
\]
The forward direction uses compactness of \(c\) to retain finitely many summands from each operand, grouped into \(b,d\) by disjoint union. The reverse direction is immediate. This preserves enumerability. In the proper case decompose \(c\) into finitely many smooth projective integral predicates. By Lemma~\ref{l:generic} each lies below \(U\vee V\) exactly when it lies below at least one operand. This finite test adds no quantifier block.

At depth two a failure of \eqref{eq:ideal} has an existentially quantified conjunction of a c.e.\ and a co-c.e.\ condition, hence is \(\sig 2\). At depth \(r\ge3\) the corresponding conjunction is of a \(\piz{r-1}\) and a \(\sig{r-1}\) condition. With the initial existential quantifier it is \(\sig r\). These bounds are uniform in the syntax tree by effective closure under finite conjunctions and disjunctions at each level after the indicated quantifier steps.
\end{proof}

\hd{From membership to decisions}
Since each expression is the union of its tests,
\[
 U\not\le V\quad\Longleftrightarrow\quad
      \exists c\ (c\in I_U\ \wedge\ c\notin I_V).
\]
This existential quantifier over a single test code adds at most one block by the preceding argument, giving the \(\piz{r+1}\) upper bound for inclusion and equality. For representability, existentially quantify a finite-type presentation and compare. When \(U\) is proper and compact, a finite subcover by proper summands gives a projective representative, so the proper tests suffice for the unrestricted existence question too. A prescribed dimension bound on a proper representative is enforced by enumerating smooth projective unions of that bound. Apply Lemma~\ref{l:compact} for first-order definability.

\hd{Number fields}
For a number field \(L\), \(U(L)=1\) exactly when \(\fld L\le U\), by monotonicity. Number fields and any of the specified degree restrictions are effectively enumerable. The positive evaluations of a candidate finite-type representative are uniformly c.e.\ by enumerating tuples of elements in a number field and testing the affine equations. Searching for a discrepancy thus gives the same comparison upper bounds, also between a candidate and an expression. Quantifying the candidate gives the asserted trace upper bounds.

\section{Encoding an enumeration by a curve}\label{sec:curve}

\subsection{The geometric statement}

We give one construction for two pairs of primes. Use \((p,\ell)=(2,3)\) or \((3,2)\). The prime \(p\) controls a reduced norm. The field labels have degrees that are powers of \(\ell\). This separation is what lets us test an enumeration over arbitrary constant fields.

Fix finitely many monic polynomials \(h_b(t,Z)\in\Z[t,Z]\) of positive \(Z\)-degree, with \(h_b(0,Z)\) a power of \(Z\). For each format \(b\) fix a computable list of allowed positive integers \(t\) such that each root generates a specified Galois field \(L_{b,t}\) of \(\ell\)-power degree. A program lists tuples of at most two such fields, represented by their formats and parameter indices. We allow the empty tuple with compositum \(\Q\). We use a fixed effective enumeration of programs, ignoring invalid entries and allowing repetitions. Denote by
\[
                   U_s=\bigvee_{\text{tuples listed by }s}\fld L
\]
the union for the composita \(L\) at program index \(s\). The empty list gives zero, while a list containing the empty tuple gives one.

\begin{theorem}[One implication for a list]\label{th:list}
Let \(T=\SB(A)\) be the Severi--Brauer variety of a division algebra \(A/\Q\) of degree \(p\), and \(R/\Q\) a degree-\(p\) splitting field of \(A\). There are a smooth projective geometrically integral curve \(C/\Q\) of genus at least two mapping to \(T\), a projective predicate \(B\), and a projective family \(Y\to\A^1\) with a morphism to \(C\), such that
\begin{equation}\label{eq:list}
             B\vee(P_C\imp P_{Y_s})=B\vee U_s
                  \qquad (s\in\N).
\end{equation}
This is an equality on all field extensions of \(\Q\). Moreover
\begin{enumerate}
\item \(B(\Q)=0\) and every negative answer for \(B\) persists under finite extensions of degree prime to \(p\).
\item \(B\) has a projective model of dimension at most \(p(p-1)\), and \(\dim Y_s\le p^2+3\). The curve has a closed point with residue field \(R\).
\item For \(p=2\) the map \(C\to T\) can be chosen of odd degree. In either construction the genus of \(C\) may be required to exceed any fixed bound.
\end{enumerate}
\end{theorem}

We call \(B\) the guard. It makes the two sides agree automatically on exceptional fields. The projective schemes \(Y_s\) may be singular or reducible. In the proof of \eqref{eq:list}, failure of \(B\) lets us restrict attention to the generic fiber over \(C\).

\subsection{A curve with prescribed derivatives}

\begin{lemma}\label{l:jets}
Given a nonempty finite list of vectors \(v_j\in\Z^m\), \(m\ge1\), there are a curve \(C\to T\) as in Theorem~\ref{th:list}, an elliptic curve \(E/\Q\) with origin \(O\), maps \(\psi_i:C\to E\) for \(1\le i\le m\), and a function \(x\in\Q(C)\) with the following properties. At distinct closed points \(Q_j\) with residue field \(R\), the functions \(\tau_j=x-a_j\), for pairwise distinct integers \(a_j\), are uniformizers. For a local parameter \(u\in\Q(E)\) at \(O\),
\[
       \psi_i(Q_j)=O,\qquad
       u(\psi_i)\equiv(v_j)_i\tau_j\pmod{\tau_j^2}.
\]
Every morphism \(C_K\to E_K\), over any extension \(K/\Q\), has a unique expression
\begin{equation}\label{eq:maps}
                  P+\sum_{i=1}^m [n_i]\psi_i,
                 \qquad P\in E(K),\quad n_i\in\Z .
\end{equation}
\end{lemma}

\begin{proof}
Choose \(E\) with nonintegral rational \(j\)-invariant, hence with geometric endomorphism ring \(\Z\). Fix an \(R\)-point of \(T\). Its image \(Q\) has degree \(p\), since \(T(\Q)=\varnothing\). On \(X=T\times E^m\times\PP^1\) blow up the closed points \((Q,O,\ldots,O,a_j)\). On each exceptional divisor mark the direction \((0,v_j,1)\) in the tangent spaces of the three factors, using \(u\) and the last coordinate \(x\). These points of the blowup still have field \(R\).

\hd{Cutting to a surface}
On the blowup take pullbacks of external products of ample bundles, twisted by a negative multiple of the total exceptional divisor. Choose first the multiplicity and then the multidegrees sufficiently large, as detailed below. For \(p=2\) choose the \(m+1\) bundles for the entire cut to a curve so that the matrix of degrees on the \(m\) elliptic factors and the line is the identity modulo two. On a general fiber over \(T\) the intersection number is the permanent of this matrix, hence odd. The congruences are compatible with arbitrary positivity on \(X\).

We need separation of jets even on the exceptional divisors. Start with a very ample bundle of the above form, which exists by relative ampleness of the negative exceptional divisor. This bundle, raised to a high power, separates all zero-dimensional subschemes of any prescribed bounded length. Tensoring with globally generated pullbacks retains that separation and allows the prescribed parities. Take successive general sections through the marks down to a surface \(S\). Bertini applies off the marks. At them require independent differentials and transversality to the exceptional divisors, possible by jet separation. All choices at geometric conjugates are made simultaneously. The successive smooth ample sections are geometrically connected.

By blowup invariance and integral weak Lefschetz \cite{Voisin}, the projections identify \(\Pic^0(S_{\qbar})\) with \((E^\vee)^m\). Indeed \(T_{\qbar}\) is projective space and the cuts down to dimension two induce isomorphisms on integral first homology compatible with the Hodge structures. This identifies the lattices, which is needed to recover integers.

\hd{The last cut}
Use a general pencil in the restriction of the last bundle to \(S\), passing through the marks. For \(q\) geometric marks, separation of all subschemes of length at most \(3q+6\) suffices for the following jet conditions on \(S\). First jets at the marks have total length \(3q\), and a second jet at one additional point has length six. At each mark the two linear terms are independent, and a general member is transverse to the exceptional curve. Away from the marks the base is finite and reduced by Bertini. At a variable unmarked point singularity imposes three independent linear conditions, and degeneracy of the quadratic term imposes at least one more condition. Varying the point costs two dimensions, so a general line avoids the closure of this bad locus. This count uses second jets simultaneously with the imposed marks. Consequently all geometric members are reduced with at most ordinary nodes, and smooth at the base points. These are open conditions available over the infinite field \(\Q\).

Blow up the pencil base. The resulting surface \(S'\) is smooth, with connected geometric fibers over the parameter line. After extending constants to \(\qbar\) it has sections from the base points. By adjunction the smooth fibers can be made to have genus larger than any prescribed bound by increasing the last bundle within its parity class. Denote the generic Jacobian by \(J_\eta\), the pencil parameter by \(z\) and an algebraic closure of \(\Q(z)\) by \(\Omega\). Restriction induces isomorphisms
\[
 \Hom_{\qbar}(E,\Pic^0(S'))\ \xrightarrow{\sim}\
 \Hom_{\qbar(z)}(E,J_\eta)\ \xrightarrow{\sim}\
 \Hom_{\Omega}(E,J_\eta).
\]
Here \(\qbar(z)\) has algebraically closed constants. The first assertion is the fixed-part theorem \cite[Theorem~4.4.1]{MB}. The second follows from \cite[Theorem~4.5.2]{MB}, since the fibers are semistable and we can take a smooth member as distinguished fiber.

\hd{Specialization}
On the smooth open of the pencil over \(\Q\), Noot's specialization theorem in the form \cite[Theorem~3.3(iii)]{MB} gives a Hilbert set of rational parameters at which specialization on geometric Hom groups has finite cokernel. This cokernel is torsion-free in characteristic zero \cite[Proposition~3.1.1]{MB}, hence zero. Choose such a smooth fiber \(C\), transverse at all marks. By compatibility of restriction and specialization \cite[diagram~(40)]{MB}, duality identifies the original projections with a basis of \(\Hom_{\qbar}(\Jac(C),E)\). This group is unchanged by algebraically closed field extension \cite[\S2.4.3]{MB}. Subtracting the resulting integral combination from a map defined over \(K\) leaves a constant which descends to \(K\) by geometric integrality. Keep \(C\) as an abstract smooth fiber. Composing its maps with the blowdowns gives the stated derivatives. Indeed a parameter transverse to the exceptional divisor gives first-order displacement proportional to \((0,v_j,1)\), so \(x-a_j\) is itself a parameter and fixes the proportionality factor. For \(p=2\) the intersection number computed above is the degree of \(C\to T\).
\end{proof}

\subsection{Two elliptic coordinates}

Reserve two slots of each format, padding unused slots by \(t=0\). The relation between a program index \(e\) and an array of parameters occurring in a listed tuple is c.e. Use a fixed integer Diophantine representation \cite{Jones} of this relation. Natural number variables, if needed, can be represented by four squares. Add a single equation \(e=s\). With auxiliary coordinates one obtains only affine linear equations and equations \(m_b=m_a^2\), since \(2uv=(u+v)^2-u^2-v^2\). Let \(h\) be the total number of integer variables. All these choices precede the value of \(s\).

Apply Lemma~\ref{l:jets} with \(m=2h\). Two points \(Z_1,Z_2\in E(K(C))\) give morphisms on \(C_K\). At each mark require both maps to specialize to \(O\). This removes their translations. Write the vectors in \eqref{eq:maps} as \((X,X')\) and \((Y',Y)\) in blocks of length \(h\). For direction \((v,w)\), the residues \(u_i\) of \(u(Z_i)/\tau_j\) are then
\[
                  u_1=vX+wX',\qquad u_2=vY'+wY ,
\]
using row vectors and the first-order formal group law. Use a separate mark for every row required below. Here \(e_a\) denotes a coordinate row, and \(\xi\) is one variable on \(\PP^1\).
\[
\begin{array}{@{}lll@{}}
\toprule
\text{Purpose}&\text{Direction}&\text{Condition at the mark}\\
\midrule
\text{remove off-diagonal blocks}&(e_a,0),\ (0,e_a)& u_2=0,\ u_1=0\ \text{respectively}\\
\text{identify the two blocks}&(e_a,e_a)&u_1=u_2\\
\text{affine equation}&(v,0)&u_1+c=0\\
\text{squaring}&(e_a,e_b)&u_2=u_1^2\\
\text{field of format }b&(e_a,0)&h_b(u_1,\xi)=0\\
\bottomrule
\end{array}
\]
In the affine row \(c\) may depend on \(s\). The first two rows give \(X'=Y'=0\) and \(X=Y\). The remaining rows therefore read one common integer vector. The root coordinate may take different values at different marks. This is why we require only one parameter for each field polynomial.

\section{A projective norm equation}\label{sec:norm}

We prove Theorem~\ref{th:list}. The marks must enforce every row of the table even over transcendental constants. To construct a point in the converse direction it will suffice to solve the equation over a number field.

\subsection{The algebra and the guard}

Choose \(a>0\) prime to \(p\) large enough that there is \(P\in\Q(C)\) with pole divisor \(a\sum_j Q_j\), by Riemann--Roch and avoidance of finitely many proper subspaces. Take \(N\ge1\) with \(pN>a\). Choose distinct large primes \(r_1,r_2\equiv1\bmod p\) split completely in the normal closure of \(R\), by Chebotarev. At these primes require smooth proper models with geometrically integral special fibers for \(C,E\), disjoint marked sections for all conjugates, and the stated parameters and maps to extend near the sections. Require also a good projective model of \(E\) with integral equations for the origin and with \(u\) a parameter along it. Require the \(a_j\) to be distinct modulo both primes and \(P\) to have no vertical divisor or poles off the indicated sections. These conditions exclude only finitely many primes. The primes can be chosen away from any prescribed finite set.

Let \(D/\Q\) be the degree-\(p\) division algebra with invariants \(1/p,-1/p\) at these two primes and zero elsewhere, by the global invariant and period--index theorems \cite{GS}. It is split at infinity, also when \(p=2\). Choose an integer \(b_0\) which is a unit and a non-\(p\)-th power modulo both primes. Thus \(Z^p-b_0\) is irreducible over the two residue fields and over \(R\). The algebra \(D_R\) is still division. Define \(B\) as the point predicate of the disjoint union
\begin{equation}\label{eq:B}
 T\ \sqcup\ \Res_{R/\Q}\SB(D_R)\
    \sqcup\ \Res_{R/\Q}\Spec\big(R[Z]/(Z^p-b_0)\big).
\end{equation}
The restrictions of scalars are projective, as is seen after separable base change using the exterior tensor product of the conjugate ample bundles. The last one is finite \'etale. The maximum dimension is \(p(p-1)\).

If \(B(K)=0\), then \(K_R=K\otimes_\Q R\) is a field. Otherwise it would have a linear factor since \(p=2\) or \(3\), giving a \(K\)-point of \(T\). Also \(D_{K_R}\) is division and \(Z^p-b_0\) has no root there. These conditions and the nonsplitting of \(A_K\) persist after every extension of degree prime to \(p\). In detail, the minimal polynomial of a generator of \(R/\Q\) remains irreducible over \(K\). If \([K':K]\) is prime to \(p\), this polynomial cannot gain a root in \(K'\). As \(p=2\) or \(3\), this rules out any factorization. Thus \(K'_R\) is a field with \([K'_R:K_R]=[K':K]\), and the same argument applies to \(Z^p-b_0\) over \(K_R\). Restriction followed by corestriction multiplies the two nonzero Brauer classes by an integer prime to their order \(p\). This proves (i), since \(B(\Q)=0\).

\subsection{Combining the tests}

Put \(B_1(X)=X\). For \(m=1,2,4,\ldots\) combine two blocks of length \(m\) by
\[
              B_{2m}(X,Y)=B_m(X)^p-b_0 B_m(Y)^p .
\]
For an arbitrary length \(m\), use the next power of two, padding the vector by zeroes as necessary. The degrees \(d_m\) are powers of \(p\), and over a field without a \(p\)-th root of \(b_0\) only the zero vector gives zero. For a multihomogeneous equation \(G\) of degrees \(e_i\) in projective blocks \(V_i\) of lengths \(m_i\), use the scalar
\begin{equation}\label{eq:normalized}
             [G]=\frac{G^d}{\prod_i B_{m_i}(V_i)^{de_i/d_{m_i}}},
             \qquad d=\max_i d_{m_i}.
\end{equation}
At a valuation where the residual forms have the same anisotropy and the coefficients are integral, primitive scaling of each block makes every denominator a unit. Thus the reduction of \([G]\) vanishes exactly when the reduced equation holds.

On \(E^2\times\PP^1_\xi\) over \(\Q(C)\), write \(u(Z_i)=[U_i:V_i]\) using the morphism \(u:E\to\PP^1\). Here \(U_i,V_i\) are the generating sections of \(u^*\OO_{\PP^1}(1)\) on the corresponding factor. They have no common zero. For row \(j\) take \([U_i:\tau_j V_i]\) as the projective readings. Use projective equations for \(Z_i=O\) and homogenize the condition of that row in the readings and \(\xi\). Apply \eqref{eq:normalized} to each equation and combine the resulting scalars by a form \(B_m\), obtaining \(H_{s,j}\). With \(\ell_j\) the Lagrange polynomials for the distinct \(a_j\), put
\begin{equation}\label{eq:H}
              H_s=\sum_j \ell_j(x)H_{s,j},\qquad
              f_s=1+P H_s^{pN}+cH_s^{2pN},\quad c=(r_1r_2)^{-1}.
\end{equation}
The \(\ell_j(x)\) are regular at every mark. If \(K_R\) is a field with no \(p\)-th root of \(b_0\), all the marked residue fields over \(K\) equal \(K_R\). At each mark all rows are integral by primitive scaling and the Lagrange coefficients select its own row. A zero of \(H_s\) there first forces \(Z_1,Z_2\) to reduce to \(O\), so their own readings are finite. A monic root equation then also forces \(\xi\) to be finite at that root mark. Thus vanishing at all marks imposes exactly the required conditions.

Use the equation
\begin{equation}\label{eq:norm}
          \Nrd_D(z)=w^p f_s,\qquad [z:w]\in\PP^{p^2},
\end{equation}
where \(z\) has \(p^2\) coordinates in a fixed basis of \(D\). To specify the projective model, write \(H_s=N_s/M\) over \(\Q(C)\), taking for \(M\) a product of the normalizing forms from \eqref{eq:normalized} to suitable powers. The numerator and denominator are sections of the same line bundle on \(E^2\times\PP^1\), and \(M\) is independent of \(s\). Use the section
\begin{equation}\label{eq:cleared}
 M^{2pN}\Nrd_D(z)
 - w^p\big(M^{2pN}+P N_s^{pN}M^{pN}+cN_s^{2pN}\big).
\end{equation}
Clear its coefficient poles on \(C\) by a single effective divisor. This is possible uniformly in \(s\) since the coefficients are polynomial in \(s\) with only finitely many rational functions on \(C\) as coefficients. Its zero scheme gives a projective family over the \(s\)-line with fibers in
\[
                 C\times E^2\times\PP^1\times\PP^{p^2}.
\]
The section is nonzero for each parameter. Indeed \(M\) is nonzero at \((O,O,0)\) over \(\Q(C)\), so the coefficient of the norm is nonzero. The ambient dimension is \(p^2+4\), whence \(\dim Y_s\le p^2+3\).

In fact whenever \(K_R\) is a field with no \(p\)-th root of \(b_0\), the denominator \(M\) never vanishes on \(K(C)\)-points. A \(p\)-th root in \(K(C)\) would have valuation zero at a mark and reduce to a root in \(K_R\). The reading pairs have no common zero over \(K(C)\) since \(\tau_j\) is invertible there. Anisotropy therefore applies to every factor of \(M\). Clearing coefficient poles affects only closed fibers over \(C\).

\subsection{Necessity over arbitrary fields}

Suppose \(B(K)=0\). By \eqref{eq:genericC}, the implication in \eqref{eq:list} asks for a rational map \(C_K\rat (Y_s)_K\). Its composite to \(C_K\) cannot be constant since \(T(K)=\varnothing\). It extends to a self-map and is an automorphism by Riemann--Hurwitz. Precomposing with the inverse, we can therefore test \eqref{eq:norm} above the prescribed generic point.

We record precisely what the rest of this argument needs. Once the composite has been made the identity, it suffices that \(K_R\) be a field, that \(D_{K_R}\) be division, and that \(b_0\) have no \(p\)-th root in \(K_R\). At a mark with valuation \(v\), division gives
\[
                 v(\Nrd_D(z))=p\min_i v(z_i)\quad(z\ne0)
\]
by scaling to a primitive vector and reducing. In particular \(w=0\) is impossible. If \(H_s\) were a unit at this mark, the term \(PH_s^{pN}\) alone would have negative order and \(f_s\) would have a pole of order \(a\) there, contrary to the valuation formula. Thus \(H_s\) vanishes at every mark, and \(f_s\) has value one there. The table in Section~\ref{sec:curve} now gives a listed tuple with each required root in \(K_R\). The degree of each root over \(K\) is an \(\ell\)-power by Galois theory and divides \(p\). All roots are therefore in \(K\), proving \(U_s(K)=1\).

\subsection{Sufficiency over the listed fields}

Suppose a listed compositum \(L\) embeds in \(K\). It is a Galois number field of \(\ell\)-power degree, so all its local degrees are prime to \(p\). Also \(B(L)=0\) by part (i). Choose integer witnesses, form the two maps in the table with zero translations and the corresponding diagonal blocks, and interpolate the required root values \(\xi_j\) by
\[
                            \xi=\sum_j\ell_j(x)\xi_j .
\]
Use zero at the other marks. The values are algebraic integers by monicity. Then \(H=H_s\) vanishes at the marks and \(f=f_s\) is nonzero there. We prove that \(f\) is a norm over \(L(C)\).

\hd{Local-global input}
For a field \(F\) of characteristic zero the reduced norm criterion for algebras of prime degree \cite[Theorem~12.2]{MS} identifies the obstruction with
\[
             [D_F]\cup (f)\in H^3(F,\mu_p^{\otimes2}).
\]
For \(F=L(C)\), restriction to the fields \(L_v(C)\) over all completions is injective on this group by Kato's theorem \cite{Kato}, also \cite[Theorem~0.1, \(d=1\)]{Jan}. This applies because \(L\) is algebraically closed in \(L(C)\) by geometric integrality. Only places over \(r_1,r_2\) remain, since \(D\) splits at every other place, including all archimedean places. For a smooth proper model \(\mC/\OO_{L_v}\) at such a place, the residue map
\[
 H^3(L_v(C),\mu_p^{\otimes2})\longrightarrow
      \bigoplus_{y\in\mC^{(1)}} H^2(\kappa(y),\mu_p)
\]
is injective. Its kernel is the degree-two Kato homology of the regular surface, which vanishes by \cite[(8.1) and Theorem~8.1(2)]{KS}. The coefficient prime is invertible here. Since residues factor through completions, we need only check the norm at these divisors.

\hd{An estimate near every conjugate of a mark}
Fix \(v\mid r_i\) and let \(r=r_i\). If \(J/L_v\) is finite of degree prime to \(p\), both the ramification index and the residue degree of \(J/\Q_r\) are prime to \(p\). In particular the reduction of \(b_0\) acquires no \(p\)-th root in the residue field. The marks split over \(\Q_r\) by the choice of \(r_i\).

In the completed local ring \(\OO_{L_v}[[\tau_j]]\) of a marked section at its reduction, all the fixed elliptic maps specialize to \(O\) along that section. The formal group law, also for negative integer multiples, puts \(u(Z_i)\) in \(\tau_j\OO_{L_v}[[\tau_j]]\). Thus after canceling \(\tau_j\), the reading block \([u(Z_i)/\tau_j:1]\) and the origin chart blocks are primitive over this ring. Other \(\tau_k\) are units. Interpolation is integral, and all normalizers are units on primitive blocks since the residue degree is prime to \(p\). The constant term of \(H\) vanishes by the exact equations. For a point \(Q'\) specializing to the section over a finite extension \(J/L_v\) of degree prime to \(p\), away from the mark itself, we obtain
\begin{equation}\label{eq:disk}
       v_r(H(Q'))\ge v_r(\tau_j(Q'))>0,\qquad
       v_r(P(Q'))\ge-a\,v_r(\tau_j(Q')),
\end{equation}
where \(v_r(r)=1\). Indeed the first series lies in the ideal \((\tau_j)\), and \(P\tau_j^a\) is regular. These estimates are uniform in the integer witnesses.

\hd{Horizontal divisors}
At a closed point of the generic curve the residue field \(J\) is a finite extension of \(L_v\). If \(p\mid[J:L_v]\), the residual algebra splits by the local invariant formula. Its Severi--Brauer point lifts by smoothness, so the completed algebra splits. Otherwise every unit is a norm by surjectivity of reduced norms over nonarchimedean local fields \cite{Reiner} and smooth lifting at an invertible element. It suffices that the order of \(f\) be divisible by \(p\). At marks the value is one. At any other pole the last term in \eqref{eq:H} dominates and the order is divisible by \(p\).

A zero at a remaining point \(Q'\) would require \(H(Q')\) finite and nonzero. Write \(z=v_r(H(Q'))\). The three valuations are
\begin{equation}\label{eq:three}
                  0,\qquad v_r(P(Q'))+pNz,\qquad -1+2pNz .
\end{equation}
The outer two are distinct. Equality would give \(z=1/(2pN)\), outside \(e(J/\Q_r)^{-1}\Z\) since \(p\nmid e(J/\Q_r)\). If \(v_r(P(Q'))\ge0\), the middle term is strictly above their average. Otherwise the point specializes to a mark, and \eqref{eq:disk} makes the middle term strictly positive. In both cases the minimum is unique, impossible at a zero.

\hd{The vertical divisor}
If \(H=0\) identically the assertion is immediate. Otherwise the generic point of the integral special fiber gives the same calculation with \(v_r(P)=0\), and the value group is \(e(L_v/\Q_r)^{-1}\Z\). The unique leading term is \(1\) or \(cH^{2pN}\). Both are norms since \(c\) is a norm over \(L_v\). The quotient by the leading term is a principal unit, hence a \(p\)-th power by Hensel's lemma. This concludes the divisor checks.

The resulting \(L(C)\)-point of \eqref{eq:norm} extends to \(K(C)\). The two sides of \eqref{eq:list} now agree wherever the guard is false and are both true elsewhere. This proves Theorem~\ref{th:list}.

\section{Cyclic fields with a common subfield}\label{sec:labels}

To encode a universal quantifier we add a field carrying the integer to be tested. We want one fixed disjunct to make all such auxiliary fields irrelevant after the computation. For this purpose every auxiliary field will contain the same field \(F\) of degree \(\ell\), and the fields used to read the final answer will avoid \(F\).

\subsection{One parameter for each field}

Let \(D_0/\Q\) be cyclic of degree \(\ell^2\), with generator \(\sigma\). Choose a \(\Q\)-basis consisting of conjugate algebraic integers. Use \(\Q(\zeta_5)\) for \(\ell=2\) and the maximal real subfield of \(\Q(\zeta_{19})\) for \(\ell=3\). In both cases take \(\sigma\) induced by squaring the root of unity. The conjugates \(\alpha_i\) of \(\zeta_5\), respectively of \(\zeta_{19}+\zeta_{19}^{-1}\), form such bases by linear independence of the nontrivial powers of a root of prime order. Write \(F\) for the degree-\(\ell\) subfield of \(D_0\).

\begin{lemma}\label{l:indep}
One can compute positive integers \(t\) in an infinite sequence and cyclic degree-\(\ell\) fields \(D_t\) jointly linearly disjoint from one another and from \(D_0\). For every subgroup \(H\le G=(\Z/\ell^2)\times(\Z/\ell)\) there is a monic \(h_H(t,Z)\in\Z[t,Z]\) with \(h_H(0,Z)=Z^{[G:H]}\) such that each root at a selected \(t\) generates \((D_0D_t)^H\) under the identifications below.
\end{lemma}

\begin{proof}
For \(\ell=2\) take distinct primes \(t\ne5\) and \(D_t=\Q(\sqrt t)\), with basis \(\beta_0=1+\sqrt t,\ \beta_1=1-\sqrt t\), interchanged by the generator. For \(\ell=3\) use Shanks's polynomial \cite{Shanks}
\[
       g_t(X)=X^3-tX^2-(t+3)X-1,\qquad d_t=t^2+3t+9 .
\]
It is irreducible for every positive integer \(t\) by the rational root test. For a root \(y\), the other two are obtained by iterating \(y\mapsto-1/(y+1)\). In cyclic order the conjugates are
\[
  \beta_0=y,\qquad \beta_1=y^2-(t+1)y-2,\qquad
  \beta_2=-y^2+ty+t+2.
\]
Their coordinate determinant in \(1,y,y^2\) has absolute value \(t\). Thus they are a normal basis of the cyclic field \(D_t=\Q(y)\).

For the cubic sequence, at each step choose a new prime \(q>3\), \(q\equiv1\bmod3\), avoiding \(19\) and all previous \(d_t\). The discriminant \(-27\) of the quadratic \(d_t\) is a nonzero square modulo \(q\). Choose a positive \(t\) with \(q\Vert d_t\) by lifting a simple root modulo \(q\) while avoiding its one lift modulo \(q^2\). The translate
\[
                    g_t(X+t/3)=X^3-(d_t/3)X-(2t+3)d_t/27
\]
is Eisenstein at \(q\). Since \(\operatorname{disc}(g_t)=d_t^2\), the previous compositum is unramified at \(q\). The new cubic field is ramified at \(q\), so it is not contained in the previous compositum. Its degree is prime and it is Galois, proving disjointness by induction. For \(\ell=2\) use odd primes in increasing order, with the same ramification argument.

In both cases identify \(G\) by the two cyclic actions on the indices of the bases. Put
\begin{equation}\label{eq:coset}
             h_H(t,Z)=
             \prod_{g\in G/H}\left(Z-t\!\sum_{(i,j)\in g+H}\alpha_i\beta_j\right).
\end{equation}
At each selected \(t\) the products \(\alpha_i\beta_j\) are a basis. The sums for distinct cosets are distinct, and the stabilizer of any root is exactly \(H\). This proves the field assertion.

Compute the product formally over \(\OO_{D_0}[t]\), reducing powers by the monic relation \(y^2=t\) or \(g_t(y)=0\). At infinitely many chosen integers, each coefficient specializes to a rational number by invariance. Since \(1,y,\ldots,y^{\ell-1}\) are independent over \(D_0\) at each such integer, all positive powers of \(y\) have identically zero coefficients. The remaining polynomials are fixed by \(\sigma\), hence belong to \(\Z[t]\). The factor \(t\) inside the product allows padding at zero. For example, for the untwisted cubic field one sums over the full first coordinate. Since \(\sum_i\alpha_i=-1\), the roots are \(-t\beta_j\), and the polynomial is
\[
 Z^3+t^2Z^2-t^2(t+3)Z+t^3 .\qedhere
\]
\end{proof}

\subsection{Adding one label at a time}

Partition the sequence effectively into one field per \(i\in\N\) and one field per pair \((j,c)\), where \(j\) ranges over the nonempty finite strings of natural numbers and \(c\in\N\). The latter index provides infinitely many copies of each label. The abelian compositum \(M\) with \(D_0\) has continuous character group
\[
 \mathcal X=(\Z/\ell^2)\chi\ \oplus\!
           \bigoplus_i(\Z/\ell)\lambda_i\ \oplus\!
           \bigoplus_{j,c}(\Z/\ell)\eta_{j,c}.
\]
The generators correspond to the chosen cyclic actions, with values \(1/\ell^2\) or \(1/\ell\) in \(\Q/\Z\). A finite subfield \(D\subseteq M\) corresponds to the finite subgroup \(\mathcal X(D)\) trivial on \(\Gal(M/D)\). Composita give sums of subgroups. Associate to a character the fixed field of its kernel. Use the fields
\[
 \begin{array}{@{}lll@{}}
 \toprule
 \text{Field} &\text{Character}&\text{Degree}\\
 \midrule
 F &\ell\chi&\ell\\
 E_{i,b}\quad(0\le b<\ell)&\lambda_i+b\ell\chi&\ell\\
 L_{j,c}&\chi+\eta_{j,c}&\ell^2\\
 \bottomrule
 \end{array}
\]
and put \(E_i=E_{i,0}\). These formats occur in Lemma~\ref{l:indep}. The carrier and marker kernels on \((u,v)\in G\) are defined by \(v+bu=0\bmod\ell\) and \(u+\ell v=0\bmod\ell^2\), respectively. All coefficients are thus read from a single integer at a mark.

Define the finite sets
\[
       I(D)=\{i:E_{i,b}\subseteq D\text{ for some }b\},\qquad
       J(D)=\{j:L_{j,c}\subseteq D\text{ for some }c\}.
\]
We call their elements carrier labels and marker labels. Carrier labels record answers. Marker labels supply quantifiers.

\begin{lemma}[Adding markers]\label{l:fresh}
If \(F\nsubseteq D\) then \(J(D)=\varnothing\). Every finite enlargement \(J'\supseteq J(D)\) occurs as \(J(D')\) for a finite \(D'\supseteq D\) in \(M\) with \(I(D')=I(D)\).
\end{lemma}
\begin{proof}
The first assertion follows from \(\ell(\chi+\eta_{j,c})=\ell\chi\). For a missing \(j\) take \(\eta=\eta_{j,c}\) outside the finite coordinate support of \(A=\mathcal X(D)\). Adjoining \(L_{j,c}\) gives \(A'=A+\langle\chi+\eta\rangle\). The elements with zero new coordinate form exactly \(A+\langle\ell\chi\rangle\), since the coefficient of \(\chi+\eta\) must be divisible by \(\ell\). This leaves carrier labels unchanged because every twist by \(\ell\chi\) is tested. If \(\ell\chi\in A\) the old part is unchanged. Otherwise \(A\) has exponent dividing \(\ell\), since an element of order \(\ell^2\) would generate \(\ell\chi\) among its multiples. In that case the enlarged old part still has exponent dividing \(\ell\), so it cannot activate an old marker. The new coordinate contributes exactly label \(j\). Repeat with fresh copies.
\end{proof}

\begin{example}
For \(\ell=3\) start with the field of \(\lambda_i+3\chi\) alone. Adjoining a marker makes \(3\chi\) available and hence introduces \(\lambda_i\). Testing only the untwisted field would change the answer for \(i\). Testing all three twists assigns the same label before and after adjoining the marker.
\end{example}

\section{From field extensions to number quantifiers}\label{sec:logic}

\subsection{Passing to finite states}

Apply Theorem~\ref{th:list} to the formats of Section~\ref{sec:labels}. Fix its guard \(B\) from now on. On a poset, an upper set contains every successor of each member. For upper sets put
\[
       (U\to V)(D)=1
           \quad\Longleftrightarrow\quad
       \forall D'\ge D\ (D'\in U\ \Longrightarrow\ D'\in V).
\]
This is the Heyting implication of the lattice of all upper sets.

\begin{lemma}\label{l:transfer}
For upper sets of finite subfields of \(M\) define
\[
                \Phi(U)=B\vee\bigvee_{D\in U}\fld D .
\]
This map preserves arbitrary unions and finite intersections into the interval \([B,1]\), is injective and satisfies
\[
                       \Phi(U\to V)=\Phi(U)\imp\Phi(V).
\]
\end{lemma}
\begin{proof}
All finite subfields are Galois. Thus containment in a field is unambiguous after choosing an algebraic closure, and two simultaneous embeddings give the compositum. This proves the lattice assertions, with empty union interpreted as \(B\). At a finite \(D\subseteq M\), \(B(D)=0\) and evaluation recovers membership of \(D\) in \(U\). The inclusion from left to right in the formula follows by meeting with \(\Phi(U)\).

If the reverse inclusion fails, take a witnessing field and descend a point of a finite-type summand of the right side to a finitely generated subfield \(K\). The left side still fails there by monotonicity. Embed \(M\) into an algebraic closure of \(K\). Then \(D=K\cap M\) is finite since \(K/\Q\) is finitely generated. Failure on the left gives \(D'\supseteq D\) finite with \(D'\in U\setminus V\). Now \((KD')\cap M=D'\) by restriction from \(\Gal(KM/K)\) to \(\Gal(M/D)\). Indeed its image is closed with fixed field \(D\), so is the full group, and one can then take the subgroup fixing \(D'\). Since \([KD':K]\) is an \(\ell\)-power, \(B\) stays false. Thus \(\Phi(U)\) holds and \(\Phi(V)\) fails at \(KD'\), contradicting \eqref{eq:open}.
\end{proof}

The persistence condition on the guard also has a converse. For a finite-type predicate \(B\), preservation of implication in Lemma~\ref{l:transfer} holds precisely when
\[
       B(K)=0\quad\Longrightarrow\quad B(KD)=0
              \quad\text{for every finite }D\subseteq M .
\]
Sufficiency follows from the same descent argument. For necessity the implication of the principal upper set generated by \(D\) into the empty set is empty, since every finite subfield has a common upper bound with \(D\). Its image must be \(B\). But if \(B(KD)=1\), every extension of \(K\) containing a copy of \(D\) satisfies \(B\) by normality of \(D\). Thus \((B\vee\fld D)\imp B\) holds at \(K\) by \eqref{eq:all}, forcing \(B(K)=1\).

\begin{example}[Why the completion matters]\label{ex:sem}
Use two disjoint infinite subsequences \(D_{t_i},D_{t'_i}\) of the independent degree-\(\ell\) fields in Lemma~\ref{l:indep}. The rules
\[
           U=B\vee\bigvee_i\fld{D_{t_i}},\qquad
           V=B\vee\bigvee_i\fld{D_{t_i}D_{t'_i}}
\]
have depth-one expressions by Theorem~\ref{th:list} if we choose these subsequences computably. Let \(K\) be the union of the finite composita \(D_{t'_0}\cdots D_{t'_n}\). Every extension of \(K\) satisfying \(U\) satisfies \(V\), because all the fields \(D_{t'_i}\) already embed in \(K\). But \(U\imp V\) is false at \(K\). Any finite-type witness for it would descend to a finite compositum of the \(D_{t'_i}\). Adjoin a \(D_{t_j}\) with \(D_{t'_j}\) missing there. Independence and the \(\ell\)-power degree give \(U=1,\ V=0\) on that extension, a contradiction. Thus the all-extension test from \eqref{eq:all} cannot simply be iterated at arbitrary fields.
\end{example}

Let \(\mathcal S\) be the poset of finite sets of nonempty strings ordered by inclusion. We use strings of natural numbers, as in Section~\ref{sec:labels}. Pullback along \(D\mapsto J(D)\) preserves implication. Indeed, the states of all extensions of \(D\) among finite subfields of \(M\) are precisely the finite supersets of \(J(D)\) by Lemma~\ref{l:fresh}. A c.e.\ list of generators of size at most two for an upper set of states becomes a c.e.\ list of tuples of at most two marker fields by enumerating all copies. Theorem~\ref{th:list} and Lemma~\ref{l:transfer} therefore translate any finite expression in such lists to a geometric expression at a cost of at most one extra level of depth.

\subsection{A tree of quantifiers}

Write \(S_{\bx}\) for the set of nonempty prefixes of a nonempty string \(\bx\). Let \(G_a\) be the condition that a state contains a string of length \(a\), \(L_a\) that it contains a longer string, and \(J_{\perp}\) that it contains two incomparable strings in the prefix order. These are generated by singletons or pairs. If \(|\bx|=a\), every upper set \(U\) satisfies
\begin{align}
 (G_{a+1}\to(J_{\perp}\vee U))(S_{\bx})=1
      &\ \Longleftrightarrow\ \forall t\ U(S_{(\bx,t)})=1,\label{eq:positive}\\
 ((G_{a+1}\wedge U)\to(J_{\perp}\vee L_{a+1}))(S_{\bx})=1
      &\ \Longleftrightarrow\ \forall t\ U(S_{(\bx,t)})=0 .\label{eq:negative}
\end{align}
Indeed a successor with a string of length \(a+1\) and no incomparable strings contains a unique child state. With no longer string it is exactly that state. Each child is itself allowed, so the first test follows by monotonicity and the second by equality of states.

\begin{lemma}\label{l:tree}
For every fixed arity \(a\ge1\), a c.e.\ relation on \(\N^a\) is the restriction to \(S_{\bx}\) of an upper set generated by a c.e.\ list of singletons. A \(\piz m\) relation, \(m\ge2\), is the restriction of an expression of depth at most \(m-1\) in c.e.\ lists of singleton or pair generators. These translations are effective.
\end{lemma}
\begin{proof}
For a c.e.\ relation list the singleton containing \(\bx\) at each successful tuple. There is exactly one string of length \(a\) in the state. For \(m=2\) write the relation as \(\forall t\,R(\bx,t)\) with \(R\) c.e.\ and use \eqref{eq:positive}. For \(m>2\) write it as \(\forall t\,\neg R(\bx,t)\) with \(R\in\piz{m-1}\). Apply induction to \(R\) at length \(a+1\), followed by \eqref{eq:negative}.
\end{proof}

\subsection{Removing the markers after the computation}

A trace on the \(E_i\) alone would give a lower bound on the complexity of field evaluation. To decide finite representability we need an identity on \emph{all} fields. For \(S\subseteq\N\) define
\begin{equation}\label{eq:normal}
          A_S=B\vee\fld F\vee
               \bigvee_{i\in S}\ \bigvee_{b=0}^{\ell-1}P_{\Spec E_{i,b}}.
\end{equation}

\begin{theorem}[A global normal form]\label{th:normal}
For \(S\) c.e., \(A_S\) has a finite expression of depth at most one. For \(S\in\piz r\) with \(r\ge2\) it has one of depth at most \(r\). Its only inputs are \(B,P_C,\fld F,P_{Y_s}\) and constants. Given a defining arithmetic formula in the corresponding normal form, the expression is obtained effectively, uniformly in integer parameters.
\end{theorem}
\begin{proof}
For a c.e.\ set enumerate all the indicated twists, apply Theorem~\ref{th:list} and adjoin \(\fld F\). For \(r\ge2\) put \(V(T)=[T\cap S\ne\varnothing]\) on finite subsets of \(\N\). This is monotone and \(\piz r\) by closure under bounded disjunction. Use
\[
 V(T)=
 \begin{cases}
   \forall u\,R(T,u),&r=2,\quad R\text{ c.e.},\\
   \forall u\,\neg R(T,u),&r>2,\quad R\in\piz{r-1}.
 \end{cases}
\]
Encode each pair \((T,u)\) by one number \(t\) with computable decoding \((T_t,u_t)\). On finite subfields use Lemma~\ref{l:tree} pulled back by \(J\) to form an expression \(W_0\) of depth at most \(r-2\) in c.e.\ lists such that
\[
                J(D)=\{(t)\}\quad\Longrightarrow\quad
                W_0(D)=R(T_t,u_t).
\]
The string \((t)\) here has length one.

Three more upper sets of fields are needed. Let \(G\) detect a length-one marker, \(H\) detect at least two distinct marker labels, and \(U\) detect a length-one marker \((t)\) together with some carrier label outside \(T_t\). Each has a c.e.\ list of generators of at most two fields, including all twists and copies. On finite subfields form
\begin{equation}\label{eq:Z}
            Z=\begin{cases}
                G\to(H\vee U\vee W_0),& r=2,\\
                (G\wedge W_0)\to(H\vee U),&r>2 .
               \end{cases}
\end{equation}
If \(F\nsubseteq D\), there are initially no markers. At a successor \(D'\) where \(G\) holds and \(H,U\) fail we have
\[
          J(D')=\{(t)\},\qquad I(D)\subseteq I(D')\subseteq T_t .
\]
When \(V(I(D))=1\), monotonicity gives \(V(T_t)=1\). Thus \(W_0(D')\) is true in the first row of \eqref{eq:Z}, and false in the second. In the second row this makes the antecedent false. When \(V(I(D))=0\), take a counterexample \(u\) and the code \(t\) of \((I(D),u)\). Lemma~\ref{l:fresh} produces a successor with just that marker and unchanged carriers. This violates the respective implication. Thus \(Z(D)=V(I(D))\) whenever \(F\nsubseteq D\).

Adjoin the upper set of fields containing \(F\). The resulting upper set consists exactly of fields containing \(F\) or a carrier from the selected list. Its image under \(\Phi\) is \eqref{eq:normal}, on all extensions by Lemma~\ref{l:transfer}. Formula~\eqref{eq:Z} costs at most \(r-1\) levels, and replacing the lists by \eqref{eq:list} costs at most one more. The choices of geometric data were made once. Their finite rational descriptions can be fixed in the reduction, and the only variable parameters in the families are program indices.
\end{proof}

\section{The reductions}\label{sec:reductions}

\subsection{Distinguishing the terms of a union}

We first work with either prime pair. Recall the predicates \(A_S\) in \eqref{eq:normal}.

\begin{proposition}\label{p:private}
One has \(A_S(E_i)=1\) precisely for \(i\in S\). Thus \(A_S\le A_{S'}\) precisely for \(S\subseteq S'\). The following are equivalent.
\begin{enumerate}
\item The set \(S\) is finite.
\item \(A_S\) has a projective representative on all fields.
\item Some finite-type scheme agrees with \(A_S\) on all number fields of degree prime to \(p\).
\end{enumerate}
\end{proposition}

\begin{proof}
The guard fails at \(E_i\). The only character line in \eqref{eq:normal} contained in \(\langle\lambda_i\rangle\) is that of \(E_i\). This proves the evaluation and order statements. Finite sets give finite disjoint unions. Conversely, compactness on all fields would give a finite subcover of \eqref{eq:normal}, which would miss a test field if \(S\) were infinite.

To prove (iii) implies (i) we need a different argument. Suppose \(S\) is infinite and \(X\) is a representative as in (iii). Then \(X(\Q)=\varnothing\). Stratify \(X_{\rm red}\) into finitely many smooth integral quasi-projective pieces over \(\Q\). Some piece \(X_0\) has \(E_i\)-points for infinitely many \(i\in S\). Each gives a closed point of degree exactly \(\ell\), by primality. The algebraic closure of \(\Q\) in \(\Q(X_0)\) embeds into every such residue field, since the local rings are integrally closed. Hence it is \(\Q\), so \(X_0\) is geometrically integral and of positive dimension. Its index, the gcd of the degrees of its closed points, divides \(\ell\).

By the symmetric specialization theorem of Kadets \cite[Theorem~1.1]{Kadets}, applied to the identity cover, every sufficiently large multiple \(n\) of the index occurs as the degree of a closed point with full symmetric Galois group on its conjugates. Take \(n>\ell\) a sufficiently large multiple of \(\ell\) prime to \(p\). The residue field has no nontrivial proper subfield, since \(S_{n-1}\) is maximal in \(S_n\). It contains neither \(F\) nor any carrier field. The guard still fails by Theorem~\ref{th:list}(i), contradicting (iii).
\end{proof}

\subsection{Which index sets are needed?}

Let \(\mW_e\) be the c.e.\ set enumerated by program \(e\). We recall the index arguments to keep track of the shift in depth. We use the usual enumeration and jump theorems, including their relativizations, as in \cite{Soare} and \cite[Propositions~17.4--17.5 and Theorem~17.7]{Marks}. All parameters in the following reductions are natural numbers.

\hd{Comparison}
For depth one take \(S=\mW_e\) and test \(\N\subseteq S\), or equality with \(\N\). This is \(\piz2\)-complete, since one can enumerate \(x\) when a witness for the inner existential quantifier of a given \(\forall x\exists y\) condition is found. At depth \(r\ge2\) test \(S\subseteq\varnothing\), or equality with the empty set, for a uniformly \(\piz r\) set \(S\). Nonemptiness represents every \(\sig{r+1}\) condition by using the leading existential variable as the set element.

\hd{Finiteness}
Finiteness of c.e.\ sets is \(\sig2\)-complete. To reduce \(\exists x\forall y\,R(e,x,y)\) with computable \(R\), enumerate the running least candidate \(x\le s\) passing all tests \(y\le s\), using \(s+1\) if there is none. The values are eventually constant if a witness exists and unbounded otherwise.

For any oracle \(O\), cofiniteness of \(O\)-c.e.\ sets is \(\Sigma^0_3(O)\)-complete. The upper bound follows by asking for a cutoff. For a condition
\(\exists x\forall y\exists z\,R^O(e,x,y,z)\) with \(O\)-computable matrix, track at stage \(s\) the longest initial interval of \(y<s\) with witnesses \(z\le s\), for each \(x\le s\). Protect one fresh integer greater than \(s\) for each new index \(i\le s\). Move the integer of \(i\) to a fresh value greater than \(s\) whenever the interval grows for some \(x\le i\), enumerating the old value. Enumerate every unprotected number up to \(s\). If \(x\) works, all indices \(i\ge x\) move infinitely often, leaving only finitely many omissions. If no \(x\) works, every index settles and the complement is infinite.

Taking \(O=0^{(r-1)}\), the complements of the oracle enumerations are uniformly \(\piz r\), and their finiteness is \(\sig{r+2}\)-complete. Post's theorem supplies ordinary arithmetic formulas effectively. The conversion of formulas to geometric expressions in Theorem~\ref{th:normal} uses no oracle.

\begin{proof}[Proof of Theorem~\ref{th:trace}]
The upper bounds are those of Proposition~\ref{p:upper} and its consequences. Theorem~\ref{th:normal} and Proposition~\ref{p:private} realize the claimed evaluation classes and transfer the preceding comparison and finiteness tests to both domains. The inputs have the dimensions in Theorem~\ref{th:list}. For the quadratic tests take any division algebra of degree three over \(\Q\) and a maximal subfield. Such algebras exist by the global invariant theorem.
\end{proof}

\subsection{Keeping the arithmetic observations fixed}

Use \((p,\ell)=(2,3)\) throughout the rest of the paper. We now construct two fixed schemes whose predicates agree on the prescribed arithmetic fields but disagree on all the function fields used to read the answers.

Choose the outer algebra \(A\) of Theorem~\ref{th:list} ramified at exactly two odd primes. Choose a quadratic \(R\) inert at both, so \(A_R\) splits. Take the two primes of \(D\) away from those of \(A\), and fix one ramified prime \(v\) of \(A\) and one ramified prime \(u\) of \(D\). Thus \(u\) splits in \(R\).

For a second application of Theorem~\ref{th:list}, use the same list formats and a quaternion algebra \(A'\) ramified at four other odd primes, all split in \(R\). Choose a quadratic \(R'\) inert at these four primes and split at \(v,u\). Such choices follow by prescribing square and nonsquare units by the Chinese remainder theorem. Then \(R'\) splits \(A'\). Write \(T'=\SB(A')\), and denote the second curve, guard and family by \(W,B',V_t\). We impose three additional choices for Section~\ref{sec:single}. Require \(g(W)>g(C)\), choose the elliptic curve \(E'\) of this second construction so that \(\Hom_{\qbar}(\Jac(C),E')=0\), and take the two ramified primes of its norm algebra \(D'\) split completely in \(RR'\). The genus is available by Lemma~\ref{l:jets}, and the prime conditions by Chebotarev.

For the elliptic curve, \(\Jac(C)_{\qbar}\) has only finitely many elliptic isogeny factors by complete reducibility. For each prime \(q\) choose an elliptic curve over \(\Q\) with \(j=1/q\). Curves on this list for different primes are never geometrically isogenous. Indeed, integrality of \(j\) at a given finite place is preserved by isogenies. Factor an isogeny over \(\qbar\) into prime-degree isogenies and use the classical modular polynomial, integral and monic in the target variable \cite{Suth}. Apply the dual isogeny for the converse. We may thus choose \(E'\) as required, still with nonintegral rational \(j\)-invariant.

The morphism \(W\to T'\) has odd degree, and the \(R'\)-mark supplies points over \(\Q_v,\Q_u\). Let \(T_*\) be the conic of the quaternion class \(\beta\) ramified at exactly two of the four primes of \(A'\). Set
\[
           J_*=P_{W\times T_*},\qquad K_i=E_i(W).
\]

\begin{lemma}\label{l:interval}
All elements of \([J_*,P_W]\) have regular hull \(1\) and agree with \(P_W\) on all algebraic extensions of \(\Q\) and all extensions of its completions. For each \(i\),
\[
       P_W(K_i)=1,\qquad J_*(K_i)=B(K_i)=0,\qquad
      \big(A_S(K_i)=1\ \Longleftrightarrow\ i\in S\big).
\]
\end{lemma}
\begin{proof}
If \(W\) has a point over a number field, \(A'\) splits there. At each completion of \(\Q\), \(\beta\) is zero or agrees with \([A']\). Thus \(\beta\) splits everywhere locally over that number field, hence globally by the Brauer local-global theorem \cite[Theorems~1.5.34 and~1.5.36]{PoonenQ}. The same implication holds directly over extensions of completions and by descent of points over arbitrary algebraic extensions. The product \(W\times T_*\) is geometrically integral, so its function field after any base change gives a regular extension witnessing the hull assertion.

The kernel of \(\Br(\Q)\to\Br(\Q(T'))\) is generated by \([A']\), by Amitsur's theorem \cite[Theorem~5.4.1]{GS}. It misses \(\beta\). Both steps from \(\Q(T')\) to \(\Q(W)\) and then to \(K_i\) have odd degree, so \(\beta\) remains nonzero by corestriction. The generic point supplies \(P_W(K_i)=1\).

The constants of \(K_i\) are exactly \(E_i\), so \(K_i\otimes R=E_iR(W)\) is a field. At any place of \(E_i\) over \(v\) the local degree is odd. Thus \(A\) remains nonsplit there. If it split over \(K_i\), a rational map to \(T\) would give a point over that completion by Lang--Nishimura and \(W(\Q_v)\ne\varnothing\). The same argument at \(u\) over \(E_iR\) applies to \(D\), since \(u\) splits in \(R\). Finally \(b_0\) stays nonsquare in \(E_iR\) by odd degree over \(R\) and hence in \(E_iR(W)\) by regularity. This checks all parts of \eqref{eq:B}. The constants now give the last assertion as in Proposition~\ref{p:private}.
\end{proof}

For comparison and representability at \(r\ge2\) use
\begin{equation}\label{eq:G}
                 G_S=J_*\vee(P_W\wedge A_S).
\end{equation}
This lies in the interval of Lemma~\ref{l:interval}, and \(G_S\le G_{S'}\) is equivalent to \(S\subseteq S'\), by evaluation at \(K_i\). Its expansion by \eqref{eq:normal} has a finite subcover exactly for finite \(S\), since each selected \(i\) requires its own term at \(K_i\). When finite, the disjoint union of the products has dimension at most three. Thus the index tests above prove all the remaining claims for \(r\ge2\).

\subsection{A single fixed implication}

Fix a program \(s_*\) listing every \(E_i\) alone. For the second family take a computable \(t(e)\) listing just \(E_i\) for \(i\in\mW_e\). Define
\begin{align}
 A^*&=B\vee(P_C\imp P_{Y_{s_*}})=B\vee\bigvee_i\fld{E_i},\label{eq:Astar}\\
 Q_e&=J_*\vee P_{V_{t(e)}}\vee(P_W\wedge B),\notag\\
 H_e&=Q_e\vee(P_W\wedge A^*).\label{eq:He}
\end{align}
The morphism \(V_t\to W\) puts both \(Q_e\) and \(H_e\) in the same interval. To determine the effect of the varying scheme, observe that \(B'(E_i)=0\) by odd degree. Applying \eqref{eq:genericC} to the second curve, followed by Theorem~\ref{th:list}, gives
\begin{equation}\label{eq:absorb}
 P_W\wedge\fld{E_i}\ \le P_{V_{t(e)}}
 \quad\Longleftrightarrow\quad V_{t(e)}(K_i)\ne\varnothing
 \quad\Longleftrightarrow\quad i\in\mW_e .
\end{equation}
Here \(W_{E_i}=W\times_{\Q}\Spec E_i\), viewed over \(\Q\), is smooth projective integral with function field \(K_i\). Lemma~\ref{l:generic} gives the first equivalence. The second uses \(B'(E_i)=0\) and the fact that \(E_i\) contains no other \(E_j\).

\begin{proof}[Conclusion of the proofs of Theorems~\ref{th:main} and~\ref{th:fixed}]
The expansion of \(H_e\) consists of the compact part \(Q_e\) and the terms \(P_W\wedge\fld{E_i}\). By \eqref{eq:absorb} only the omitted indices need to be retained. Each omitted index is indispensable by evaluation at \(K_i\), using Lemma~\ref{l:interval} and the constants of \(K_i\). It follows that
\[
 H_e\le Q_e\ \Longleftrightarrow\ H_e=Q_e\ \Longleftrightarrow\
 \mW_e=\N,\qquad
 H_e\text{ compact}\ \Longleftrightarrow\ \N\setminus\mW_e\text{ finite}.
\]
In the compact case the indicated projective union has dimension at most seven. Totality and unrelativized cofiniteness give the two lower bounds with the one fixed implication in \eqref{eq:Astar}.

If infinitely many indices are omitted, the failure of first-order definability can also be seen directly. Take a nonprincipal ultraproduct of the corresponding \(K_i\). The compact part is false in every factor. Each fixed \(E_j\) embeds in at most one factor, so no such field embeds in the ultraproduct by the theorem of \L o\'s. Thus \(H_e\) fails there although it holds in every factor.

Together with \eqref{eq:G}, the upper bounds and Lemma~\ref{l:compact}, this proves both theorems.
\end{proof}

\hd{Where the dimensions enter}
The table records the largest dimensions used for the cubic tests. The products in the expansions are used to prove existence of a representative. They need not be computed from a positive instance.
\[
\begin{array}{@{}llc@{}}
\toprule
\text{Object}&\text{Construction}&\text{Dimension bound}\\
\midrule
\text{Input fiber}&C\times E^2\times\PP^1\times\PP^4
                  \text{ with one equation}&7\\
\text{Guard}&\Res_{R/\Q}\SB(D_R)\text{ and smaller pieces}&2\\
G_S,\ S\text{ finite} & W\text{ times the guard or fields, and }W\times T_* &3\\
\text{Compact }H_e & V_{t(e)}\text{ and the same types of products}&7\\
\bottomrule
\end{array}
\]
These are sufficient bounds for the reductions, without a minimality assertion. The varying scheme in \eqref{eq:He} occurs outside the implication. To put all variation into the consequent requires a different construction.

\section{A single implication with variable consequent}\label{sec:single}

We prove Theorem~\ref{th:single}. Retain the outer curve \(C\), the inner curve \(W\) and the choices in Section~\ref{sec:reductions}. The main difficulty is that adding a scheme to the consequent tests it over \(K(C)\), while the reduction in \eqref{eq:absorb} tests it over \(K\). We construct summands for which these tests agree.

\subsection{Which summands are unchanged?}

Write \(d(U)=P_C\imp U\). For any proper scheme \(X\),
\[
                         d(P_X)(K)=P_X(K(C))
\]
by \eqref{eq:genericC}. In particular \(d\) preserves finite joins and meets of proper finite-type predicates. For a projective scheme \(X\) put
\[
                   \mathcal R(X)=\Res_{R/\Q}(X_R).
\]
Its points over \(K\) are the points of \(X\) over the quadratic \'etale algebra \(K_R\).

\begin{lemma}\label{l:fixed}
The operation \(d\) fixes \(\fld R\), \(P_W\) and \(P_{\mathcal R(X)}\) for every projective \(X\). More generally, let \(X\to S\) be a morphism of projective schemes such that every \(K(C)\)-point of \(S\) comes from a \(K\)-point for every \(K/\Q\). Then \(d\) fixes the point predicate of
\[
                   S\times_{\mathcal R(S)}\mathcal R(X)
\]
where \(S\to\mathcal R(S)\) is the natural diagonal.
\end{lemma}
\begin{proof}
The constants in \(K(C)\) algebraic over \(K\) are just \(K\). This gives the first assertion. A rational map \(C_K\rat W_K\) is constant since \(g(W)>g(C)\ge2\), by Riemann--Hurwitz. It supplies a \(K\)-point by regularity. For the general assertion a point of the product over \(K(C)\) lies over an \(s\in S(K)\) by hypothesis. For each field factor \(L\) of \(K_R\) we obtain a point of \(X_s\) over \(L(C)\), since \(K_R\otimes_K K(C)\) has factors \(L(C)\). The \(R\)-mark gives an \(L\)-point of \(C\). Lang--Nishimura applied to the proper fiber \(X_s\) therefore gives an \(L\)-point of that fiber. Combining the points gives a \(K\)-point of the product. The reverse implication is extension of scalars. Take \(S=\Spec\Q\) for \(\mathcal R(X)\).
\end{proof}

The summand \(P_T\) of the outer guard would make \(d(B)=1\) since \(C\to T\). Replace it by the smaller predicate \(\fld R\). With \(D,b_0\) from Section~\ref{sec:norm} put
\[
 B_0=\fld R\vee P_{\mathcal R(\SB(D))}\vee
          P_{\mathcal R(\Spec\Q(\sqrt{b_0}))},\qquad Y^*=Y_{s_*}.
\]
Thus \(B_0\le B\) and \(d(B_0)=B_0\). We claim
\begin{equation}\label{eq:smaller}
 B_0\vee d(P_{Y^*})=B_0\vee P_{Y^*}\vee\bigvee_i\fld{E_i}.
\end{equation}
The right side implies the left. Indeed \(P_{Y^*}\le d(P_{Y^*})\), and \eqref{eq:Astar} gives \(d(P_{Y^*})(E_i)=1\) since \(B(E_i)=0\). Conversely suppose \(B_0(K)=0\) and take a rational map \(C_K\rat Y^*_K\). If its composite with the projection to \(C_K\) is constant, then \(C(K)\ne\varnothing\) by regularity, so \(Y^*(K)\ne\varnothing\) by Lang--Nishimura. Otherwise the composite is an automorphism. Precompose with its inverse. Now \(K_R\) is a field because \(R/\Q\) is quadratic and does not embed in \(K\). The other two disjuncts of \(B_0\) fail, so \(D_{K_R}\) is division and \(b_0\) has no square root in \(K_R\). These are exactly the remaining hypotheses in the necessity argument of Section~\ref{sec:norm}. It gives an embedding of some \(E_i\) into \(K\), proving \eqref{eq:smaller}.

\subsection{The varying summand}

For the second family \(V_t\) set
\[
 S=W\times (E')^2,\qquad
 X_t=S\times_{\mathcal R(S)}\mathcal R(V_t)
\]
using the projection onto the first three factors of its model \eqref{eq:cleared}. Every \(K(C)\)-point of \(S\) comes from \(S(K)\). For the elliptic coordinates this follows from \(\Hom_{\qbar}(\Jac(C),E')=0\), invariance under extension of algebraically closed fields and regularity of \(K(C)/K\). Thus \(d(P_{X_t})=P_{X_t}\) by Lemma~\ref{l:fixed}. The diagonal and projection give
\[
                  P_{V_t}\le P_{X_t}\le P_{\mathcal R(V_t)},
                  \qquad P_{X_t}\le P_W.
\]
These schemes form a projective family by taking restriction of scalars along \(\A^1_R\to\A^1_{\Q}\) and pulling back along the diagonal on \(S\). Concretely, over \(R\) the family is the fiber product of two copies of \(V\) over \(S\times\A^1\) with descent interchanging them. The external product of the two relative very ample bundles descends to a relatively ample bundle.

\hd{Dimension}
Over \(\qbar\), \(X_t\) is \(V_t\times_S V_t\). Above the three-dimensional base \(S\), each factor has one equation on \(\PP^1\times\PP^4\). The coefficient of the norm is generically nonzero for every \(t\) by \eqref{eq:cleared}. The locus of identically zero fiber equations is cut out locally on \(S\) by their coefficients in the two projective blocks. Thus it is closed of dimension at most two. Away from it the fiber dimension is at most four, and on it the fiber dimension is five. Hence
\begin{equation}\label{eq:dim12}
               \dim X_t\le\max\{3+2\cdot4,\ 2+2\cdot5\}=12 .
\end{equation}

\hd{Evaluation on the function fields}
We check that adjoining \(R\) creates no unwanted positive answers at \(K_i\). First, \(B'(E_iR)=0\). The two quadratic fields \(R,R'\) are distinct since their behavior at \(v\) differs. The field \(E_iR\) is cyclic of degree six and its only quadratic subfield is \(R\). Thus \((E_iR)\otimes_\Q R'=E_iRR'\) is a field. The four ramified primes of \(A'\) split in \(R\), so \(A'\) remains nonsplit over \(E_iR\) by odd local degrees over \(R\). The two ramified primes of \(D'\) split in \(RR'\). At either prime the odd local degrees over \(RR'\) preserve both nonsplitting of \(D'\) and the nonsquare residue of the corresponding normalizing integer \(b'_0\). This verifies the claim.

Now \(K_iR=(E_iR)(W)\), and the only cubic subfield of \(E_iR\) is \(E_i\). Apply Theorem~\ref{th:list} for \(W\) at the constant field \(E_iR\) and use \eqref{eq:genericC}. We obtain
\[
        P_{\mathcal R(V_{t(e)})}(K_i)=1
          \ \Longleftrightarrow\ i\in\mW_e
          \ \Longleftrightarrow\ P_{V_{t(e)}}(K_i)=1 .
\]
The last test is \eqref{eq:absorb}, so \(P_{X_{t(e)}}(K_i)\) has the same value.

Also \(P_{\mathcal R(T_*)}(K_i)=0\). Over \(R\), the ramification of \(\beta_R\) is a nonempty proper subset of that of \([A'_R]\), because all four primes split. Thus \(\beta_R\notin\langle[A'_R]\rangle\). Apply Amitsur's theorem over \(R\) and then use the odd degrees in \(R(T')\subset R(W)\subset K_iR\) as in Lemma~\ref{l:interval}.

\begin{proof}[Proof of Theorem~\ref{th:single}]
Take for \(Z_t\) the disjoint union of products specified by the identity below, using the displayed model of \(B_0\).
\begin{equation}\label{eq:target}
 P_{Z_t}=
    \big(P_W\wedge(B_0\vee P_{Y^*}\vee P_{\mathcal R(T_*)})\big)
                         \vee P_{X_t}.
\end{equation}
The fixed part has dimension at most \(1+7=8\). The varying part satisfies \eqref{eq:dim12}. As \(P_{T_*}\le P_{\mathcal R(T_*)}\), we have \(J_*\le P_{Z_t}\le P_W\). The same inequalities hold for \(d(P_{Z_t})\), since \(P_{Z_t}\le d(P_{Z_t})\le d(P_W)=P_W\).

Combining Lemma~\ref{l:fixed} with \eqref{eq:smaller} gives
\[
       d(P_{Z_t})=P_{Z_t}\vee\bigvee_i P_{W_{E_i}}.
\]
At \(K_i\), both \(B_0\) and \(P_{Y^*}\) fail since they lie below \(B\), the latter via \(Y^*\to C\to T\). The preceding evaluations therefore give
\[
       P_{W_{E_i}}\le P_{Z_{t(e)}}\quad\Longleftrightarrow\quad
       P_{Z_{t(e)}}(K_i)=1\quad\Longleftrightarrow\quad i\in\mW_e
\]
by Lemma~\ref{l:generic}. Each omitted term is indispensable at its own \(K_i\). Thus compactness of the single implication is equivalent to cofiniteness, and inclusion in \(P_{Z_{t(e)}}\) or equality with it is equivalent to totality. We have \(P_{\PP^1}\imp P_{Z_t}=P_{Z_t}\) since \(P_{\PP^1}=1\). This gives the lower bounds by the computable substitution \(e\mapsto t(e)\). The upper bounds follow from Theorem~\ref{th:main}.
\end{proof}

\section{What a fixed sequence of function fields detects}\label{sec:probes}

The fields \(K_i=E_i(W)\) detected every omitted term in two reductions. It is natural to ask whether testing a candidate representative just on these fields suffices. The answer depends on the question posed. In this section all expressions have proper inputs.

\begin{corollary}\label{cor:probe}
A predicate has a finite-type representative on the sequence \((K_i)\) if and only if its set of positive indices is c.e. In that case a projective representative of dimension at most seven suffices. For expressions of depth at most \(r\ge1\) the following hold on this sequence.
\begin{enumerate}
\item Comparison and equality are \(\piz{r+1}\)-complete.
\item At depth one there is always a representative. At depth \(r\ge2\), existence of a representative is \(\sig{r+2}\)-complete.
\end{enumerate}
For inputs promised to lie in \([J_*,P_W]\) the assertions still hold if the test domain is enlarged to include all fields of Theorem~\ref{th:fixed}(ii).
\end{corollary}
\begin{proof}
For any finite-type scheme, enumerate affine witnesses in the computable fields \(K_i\). One may take fractions of the coordinate ring of a nonempty affine open of \(W\) over \(E_i\). This is a domain, and polynomial ideal membership tests equality after cross multiplication. Conversely \eqref{eq:absorb} realizes every c.e.\ set by \(P_{V_{t(e)}}\). To match the arithmetic observations for an input in the indicated interval, take \(J_*\vee P_{V_{t(e)}}\). It lies in the interval and \(J_*(K_i)=0\) for all \(i\).

By Lemma~\ref{l:generic}, the test at \(K_i\) is membership of \(P_{W_{E_i}}\) in the ideal of the expression. Proposition~\ref{p:upper} gives the comparison upper bounds and proves the depth-one assertion. For \(r\ge2\), asking for equality of the trace with some c.e.\ set gives the \(\sig{r+2}\) upper bound. The comparison reductions already work on the \(K_i\), using \(H_e,Q_e\) for depth one and \(G_S,G_\varnothing\) for higher depths.

For the last lower bound let \(S_e\) be a uniformly \(\piz r\) family with \(\sig{r+2}\)-complete finiteness problem as in Section~\ref{sec:reductions}. Write \(\mathcal K\) for the halting set, and use a computable pairing function to put
\[
        T_e=\{\langle n,j\rangle:n\in S_e,\ j\le n,\ j\notin\mathcal K\}.
\]
These sets are uniformly \(\piz r\). If \(S_e\) is finite then \(T_e\) is finite. If \(S_e\) is infinite it is unbounded, so the second projection of \(T_e\) equals \(\N\setminus\mathcal K\). A c.e.\ set has c.e.\ projections, so \(T_e\) cannot be c.e. Use \(G_{T_e}\) in \eqref{eq:G}. Its positive indices are exactly \(T_e\) and it belongs to the interval, proving both versions of the lower bound.
\end{proof}

For example, every \(H_e\) in \eqref{eq:He} agrees with \(P_W\) on all the \(K_i\) and on all the prescribed arithmetic fields. Nevertheless, global representability of \(H_e\) is \(\sig3\)-complete. The fields \(K_i\) detect which terms are needed in a given expansion, even though agreement there need not imply global equality. For the separate problem of representation on all number fields alone, the depth-one gap in Theorem~\ref{th:trace} remains.

\Needspace{13\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\clearpage
\begin{thebibliography}{99}
\small\raggedright

\bibitem{AF} S.~Anscombe and A.~Fehm, \emph{Universal-existential theories of fields}, \href{https://doi.org/10.1017/S0013091525100771}{Proc. Edinb. Math. Soc. (2) \textbf{69} (2026), 95--124}. Numbering as in \href{https://arxiv.org/abs/2405.12771}{arXiv:2405.12771}.

\bibitem{DDF} N.~Daans, P.~Dittmann and A.~Fehm, \emph{Existential rank and essential dimension of diophantine sets}, \href{https://arxiv.org/abs/2102.06941v5}{arXiv:2102.06941v5}, 2025.

\bibitem{GS} P.~Gille and T.~Szamuely, \emph{Central Simple Algebras and Galois Cohomology}, 2nd ed., Cambridge Studies in Advanced Mathematics 165, Cambridge University Press, 2017.

\bibitem{Hay} L.~Haykazyan, \emph{Spaces of types in positive model theory}, \href{https://doi.org/10.1017/jsl.2018.84}{J. Symbolic Logic \textbf{84} (2019), 833--848}. Numbering as in \href{https://arxiv.org/abs/1711.05754}{arXiv:1711.05754}.

\bibitem{Hir} H.~Hironaka, \emph{Resolution of singularities of an algebraic variety over a field of characteristic zero, I and II}, Ann. of Math. (2) \textbf{79} (1964), 109--203 and 205--326.

\bibitem{Jan} U.~Jannsen, \emph{Hasse principles for higher-dimensional fields}, \href{https://annals.math.princeton.edu/2016/183-1/p01}{Ann. of Math. (2) \textbf{183} (2016), 1--71}. Numbering as in \href{https://arxiv.org/abs/0910.2803}{arXiv:0910.2803}.

\bibitem{Jones} J.~P.~Jones, \emph{Universal Diophantine equation}, \href{https://doi.org/10.2307/2273588}{J. Symbolic Logic \textbf{47} (1982), 549--571}.

\bibitem{Kadets} B.~Kadets, \emph{Galois specialization to symmetric points and the inverse Galois problem up to \(S_n\)}, \href{https://arxiv.org/abs/2207.13637}{arXiv:2207.13637} (2022).

\bibitem{Kato} K.~Kato, \emph{A Hasse principle for two-dimensional global fields}, with an appendix by J.-L.~Colliot-Th\'el\`ene, J. Reine Angew. Math. \textbf{366} (1986), 142--183.

\bibitem{KS} M.~Kerz and S.~Saito, \emph{Cohomological Hasse principle and motivic cohomology for arithmetic schemes}, \href{https://doi.org/10.1007/s10240-011-0038-y}{Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{115} (2012), 123--183}. Numbering as in \href{https://arxiv.org/abs/1010.5930}{arXiv:1010.5930}.

\bibitem{KR} N. A. Karpenko and Z. Reichstein, \emph{A numerical invariant for linear representations of finite groups}, with an appendix by J. Pevtsova and Z. Reichstein, \emph{Commentarii Mathematici Helvetici} \textbf{90} (2015), 667--701. \href{https://sites.ualberta.ca/~karpenko/publ/edrep-chm-resubmit2.pdf}{Author version}.

\bibitem{Li} Y.~Li, \emph{Relative implication for point spectra over the rational numbers}, \href{https://hexagonmath.org/2612.05860v1}{Hexagon 2612.05860v1} (2026), \href{https://zenodo.org/records/25514495}{Zenodo 25514495}.

\bibitem{Marks} A.~Marks, \href{https://math.berkeley.edu/~marks/notes/computability_notes_v1.pdf}{\emph{Computability theory}}, lecture notes, February 2024.

\bibitem{MS} A.~S.~Merkurjev and A.~A.~Suslin, \emph{\(K\)-cohomology of Severi--Brauer varieties and the norm residue homomorphism}, \href{https://doi.org/10.1070/IM1983v021n02ABEH001793}{Math. USSR-Izv. \textbf{21} (1983), 307--340}.

\bibitem{MB} L.~Moret-Bailly, \emph{Elliptic curves and Hilbert's tenth problem for algebraic function fields over real and $p$-adic fields}, J. Reine Angew. Math. \textbf{587} (2005), 77--143, \href{https://doi.org/10.1515/crll.2005.2005.587.77}{doi:10.1515/crll.2005.2005.587.77}. \href{https://arxiv.org/abs/math/0409103}{arXiv:math/0409103}.

\bibitem{PoonenQ} B.~Poonen, \href{https://math.mit.edu/~poonen/papers/Qpoints.pdf}{\emph{Rational Points on Varieties}}, Graduate Studies in Mathematics 186, American Mathematical Society, 2017.

\bibitem{Reiner} I.~Reiner, \emph{Maximal Orders}, London Mathematical Society Monographs 5, Academic Press, 1975.

\bibitem{Shanks} D.~Shanks, \emph{The simplest cubic fields}, \href{https://doi.org/10.1090/S0025-5718-1974-0352049-8}{Math. Comp. \textbf{28} (1974), 1137--1152}.

\bibitem{Soare} R.~I.~Soare, \href{https://doi.org/10.1007/978-3-642-31933-4}{\emph{Turing Computability: Theory and Applications}}, Theory and Applications of Computability, Springer, 2016.

\bibitem{Suth} A.~V.~Sutherland, \href{https://math.mit.edu/classes/18.783/2015/LectureNotes20.pdf}{\emph{Elliptic Curves}}, MIT 18.783, Spring 2015, Lecture 20, especially Theorem 20.13.

\bibitem{Voisin} C.~Voisin, \emph{Hodge Theory and Complex Algebraic Geometry}, I and II, Cambridge Studies in Advanced Mathematics 76 and 77, Cambridge University Press, 2002--2003.
\end{thebibliography}
\end{document}